%% file: main.tex
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Steiner systems with the most parallel classes},
  pdfauthor={Emma Vine},pdfsubject={Design theory and extremal combinatorics},
  pdfkeywords={Steiner triple system, Steiner quadruple system, parallel class, perfect matching}}
\usepackage[capitalise,noabbrev]{cleveref}
\input{notation}
\input{lean-status}
\begin{document}
\title[Steiner systems with the most parallel classes]{Steiner systems with the most parallel classes}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\begin{abstract}
A parallel class partitions the points of a Steiner system into blocks.
Which systems have the most parallel classes?
For all sufficiently large $a$, the unique maximizers up to isomorphism
among Steiner triple systems on $3^a$ and $4^a-1$ points are the
ternary affine and binary projective line systems, respectively.
For all sufficiently large $a$, the binary affine plane system is the
unique maximizer up to isomorphism among Steiner quadruple systems
on $2^a$ points. We determine each maximum up to
a factor $1+o(1)$. Thus having the most parallel classes forces the
algebraic structure: the proof recovers coordinates from the count.
\leanabstract
\end{abstract}
\maketitle
\input{introduction}
\input{expansion}
\input{models}
\input{reconstruction}
\input{comparison}
\input{directions}
\input{rows}
\input{bounds}
\input{evaluation}
\appendix
\input{localization}
\leansection
\input{disclosure}

\input{references}
\end{document}

%% file: notation.tex
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{\mathcal G}
\newcommand{\U}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\pair}[2]{\left[#1,#2\right]_m}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dlt}{\delta_d}

\newcommand{\err}{\mathcal E}

\DeclareMathOperator{\argmin}{arg\,min}
\allowdisplaybreaks[1]

%% file: lean-status.tex
\newcommand{\leanabstract}{Both parts of the theorem, including the asymptotic counts, have been verified in Lean 4.}
\newcommand{\leansection}{%
\section*{Formal verification}

The accompanying development in Lean 4.36.0 with Mathlib 4.36.0
proves \cref{thm:main}. The file \texttt{Challenge.lean} gives the
statements and \texttt{Solution.lean} imports the proofs.
In the namespace \texttt{SteinerMaxima},
part~(i) follows from \texttt{affine\_triples} and
\texttt{projective\_triples}. The statement for part~(ii) is
\texttt{affine\_quadruples}.
Each gives existence of the model, the characterization of all
maximizers and the relative estimate for each copy. For every
$\varepsilon>0$ the threshold on $n$ precedes the choice of
dimension and system.

Points are labelled by $\mathrm{Fin}\,n$. A model admits an
injective map to the specified vector space, with image the entire
space or, for projective triples, its nonzero vectors. Its blocks are
exactly the $d$-sets of sum zero. A class is counted as a set of
$n/d$ pairwise disjoint blocks. At the orders in the theorem,
once $n$ is large, $d$ divides $n$ and the falling factorial
$(n)_{d(n/d)}$ in the reference count is $n!$.

The proof evaluates linear tests of the row coefficients by shifting
the degree directly. Its summable estimate keeps one required letter
distinguished and uses $(V+j)^j/j!$ in place of the truncated
exponential in \eqref{eq:major}. It passes to the limit in the
differences of the sector terms. The comparison uses a lower
bound after deleting one model block and an upper bound after
deleting two disjoint blocks. The full two-sided estimate
\eqref{eq:model} after one deletion is not part of the final
statements. The finite example at order $27$,
the Stirling reformulation and the historical comparisons are outside
the three statements.}

%% file: introduction.tex
\section{Introduction}

A Steiner system $S(d-1,d,n)$ is a collection of $d$-subsets,
called blocks, of an $n$-point set, in which every $(d-1)$-subset
lies in exactly one block. A \emph{parallel class} is a set of
disjoint blocks covering all the points. Write $M(E)$ for the
number of parallel classes of a system $E$. We count a class once,
regardless of the order of its blocks. A resolution would partition
the entire collection of blocks into parallel classes.

Consider the ternary affine space on $27$ points.
The $13$ directions each give a class of mutually parallel lines.
Yet the line system has $17\,641$ parallel classes, the most among
the point-transitive triple systems of this order in the enumeration
of Colbourn, Magliveras and Mathon~\cite[p.~444]{CMM}. Thus even in a geometry
we count many partitions in which the lines have different directions.
We ask which systems maximize this count among \emph{all} systems
with the same parameters.

For $d\mid n$ put
\[
 b_d=d!\,(n+1-d),\qquad
 T_d(n)=\frac{n!}{(n/d)!\,b_d^{\,n/d}}.
\]

\begin{theorem}\label[theorem]{thm:main}
For every sufficiently large integer $a$ the following hold.
\begin{enumerate}
\item[\rm(i)] Among Steiner triple systems on $n=3^a$ points,
the lines of $\F_3^a$ uniquely maximize $M$ up to isomorphism.
On $n=4^a-1$ points, the unique maximizer up to isomorphism
is the line system of $\mathrm{PG}(2a-1,2)$.
In each case the maximum is asymptotic to $e^{-1/3}nT_3(n)$.
\item[\rm(ii)] Among Steiner quadruple systems on $n=2^a$ points,
the affine planes of $\F_2^a$ uniquely maximize $M$ up to isomorphism.
The maximum is asymptotic to $nT_4(n)$.
\end{enumerate}
\end{theorem}

Each model has the same description in coordinates. Take all sets of
$d$ distinct points of sum zero, omitting the zero vector from the
point set in the projective case. The negative sum of any $d-1$
distinct points completes them uniquely. For three binary points a
repeated point in the completion would force the other two to agree.
The corresponding checks for two points are immediate. For $a\ge2$,
$4^a-1\equiv7\pmod{8}$, so the two sequences of triple orders are
eventually disjoint. We do not give a numerical threshold or
determine the maximizers at other orders.

\subsection{The issue of precision}
In the triple case the estimate takes the equivalent form
\[
                \sqrt 3\, e^{1/3} n
                \left(\frac{n}{2e^2}\right)^{n/3}.
\]
The factor $n$ outside the power matters. In the proof it comes
from almost $n$ different contributions to a coefficient of a
polynomial. Equality to first order in the upper bound forces the
functions giving these contributions to behave like characters.
They will supply a coordinate system, including the missing zero
in the projective case. A separate count of changed classes
then proves exact uniqueness.

\subsection{Previous work}
For triples, Kwan~\cite[Theorems~1.1 and~1.2]{Kwan} obtained the exponential
scale $(n/(2e^2))^{n/3}\exp(o(n))$ both for the general upper
bound and for almost all triple systems of orders $3\bmod 6$.
Luria's entropy bound~\cite[Theorem~3.1]{Luria} applies to both
block sizes here. Tang and Zhao~\cite[Theorem~4.1]{TZ} give
\[
 M(E)\le (D/e^{d-1})^{n/d}\exp\big(O(n^{1-1/(d-1)})\big),
 \qquad D=\binom{n-1}{d-2}/(d-1).
\]
Indeed the vertex degree is $D$ and the ratio of the pair degree
to $D$ is $(d-1)/(n-1)$. Lee~\cite[Corollary~2.4]{Lee} studies
the count summed over matching sizes, including the case of triple
systems. The indexed abstract of Kurz~\cite{Kurz} announces, under
additional enumeration estimates, concentration for a random triple
system of order $3\bmod 6$. Along the two sequences of triple orders
in \cref{thm:main}, the centre in that announcement is asymptotic
to $1/n$ times our maximum. We have seen only the abstract and
do not use that assertion.

For the three geometries themselves, logarithmic estimates are
known. Potapov, Taranenko and Tarannikov~\cite[Theorems~5 and~8]{PTT}
treat partitions into binary affine planes and partitions of the
nonzero binary vectors into lines of the projective space.
For ternary affine lines we have consulted the Russian abstract of
Baksova and Tarannikov~\cite{BT}, which gives the corresponding
logarithmic asymptotic.
Our estimates have relative error $o(1)$ in the number of partitions.

The upper bounds alone also follow from earlier estimates for
partial matchings. Put $k=n/d$ and let $P_{k-1}$ count matchings of
size $k-1$. Removing one block gives $kM(E)\le P_{k-1}$, since
the uncovered points determine the removed block. We refer to the
author's manuscripts for \cite{partial,steiner,maximum}.
The estimate for triple systems in \cite{partial} applies to every
size below $\lfloor n/3\rfloor$. For quadruples we use
\cite[Theorem~1.1]{steiner} with no forbidden points and four
uncovered points. Uniformly over the systems these estimates give
\[
 P_{k-1}\sim
 e^{-\ind_{d=3}/3}\frac{n!}{d!\,(k-1)!\,b_d^{k-1}} .
\]
For triples this uses $(1-2/n)^{k-1}e^{1/3}\to e^{-1/3}$
to change the normalization. Division by $k$ gives the asserted
upper bounds. The questions left are attainment to relative
precision and the identification of every exact maximizer.

Exact additive descriptions of Steiner systems have a separate
history. Caggegi, Falcone and Pavone~\cite[Theorem~3.7]{CFP}
classify additive triple systems. Nilov and Polyanskii~\cite[Theorem~3]{NP}
classify finite sets in abelian groups in which every $d-1$
distinct elements extend to $d$ distinct elements of sum zero,
including the quadruple case. Here the point labels must be
deduced from the number of parallel classes. Even after we find
the labels, a small set of blocks can still violate the sum condition.

\subsection{Plan of the proof}
We first state the counting estimate in \cref{sec:expansion}.
In \cref{sec:models} we evaluate it on the three systems and study
near equality. We reconstruct the labels in \cref{sec:reconstruction}
and finish the comparison in \cref{sec:comparison}. These steps only
use the statement of the estimate.

Sections~\ref{sec:directions}--\ref{sec:evaluation} prove the estimate.
We use the polynomial method for partial matchings in
\cite{partial,steiner} and the study of equality in a transversal
bound in~\cite{maximum}. Here we need a coefficient at full coverage
even after specified points have been deleted. In particular, we
must retain a term coming from two uses of the same triple.
We include the localization argument in
\cref{sec:localization} so the proof can be read independently.

%% file: expansion.tex
\section{A counting estimate with prescribed deletions}\label{sec:expansion}

Throughout, $d=3$ or $4$ and $E$ is an $S(d-1,d,n)$ on $X$.
For $H\subset X$ with $s=|H|\le8$ and $m=n-s=dk$, let
$M_H(E)$ count partitions of $X\setminus H$ into blocks of $E$. Put
\begin{equation}\label{eq:normal}
 T_H=\frac{m!}{k!\,b_d^k},\quad
 \beta=\frac{d-1}2,\quad \dlt=\frac{\ind_{d=3}}3,\quad
 C_d=\binom d2.
\end{equation}
The factor $b_d$ always uses the original order $n$.
When $d\mid n$ we have $M_\varnothing=M$ and $T_\varnothing=T_d(n)$.

\subsection{Two distributions}
Let $q$ be the uniform distribution on ordered blocks.
Its proper marginals are uniform samples without replacement, since
each ordered tuple of $d-1$ distinct points has just one completion.
For $x\in X^d$ set
\[
 w(x)=\begin{cases}
 1 &\text{if some letters of $x$ coincide},\\
 n+1-d &\text{if the letters are distinct and form a block},\\
 0 &\text{otherwise}.
 \end{cases}
\]
On every line the sum of $w$ is $n$. Either the fixed entries
already contain a repeated letter, or there are $d-1$ choices
producing a repetition and one giving a block. Thus $p=w/n^d$
is a probability distribution whose proper marginals consist of
independent uniform draws. Its restriction to distinct tuples is
$c_n q$, where
\begin{equation}\label{eq:cn}
 c_n=\frac{(n)_d}{n^d}=1-\frac{C_d}{n}+O(n^{-2}),
 \qquad (n)_d=n(n-1)\cdots(n-d+1).
\end{equation}
On repeated tuples $p$ agrees with the independent law.

For $u\in\C^X$ write $\Lambda(u)=\E_p\prod_i u_{x_i}$.
A \emph{stationary direction} will mean a vector $u$ satisfying
\begin{equation}\label{eq:stationary}
 \E_x|u_x|^2=1,\quad \lambda=\Lambda(u)>0,\quad
 \E_p\left[\prod_{i=2}^d u_{x_i}\,\middle|\,x_1=x\right]
              =\lambda\ov{u_x}\quad(x\in X).
\end{equation}
Here and below $\E_x$ alone refers to one uniform point.
By splitting the positions into two nonempty groups, Cauchy--Schwarz
gives $\lambda\le1$. Conditioned on $x_1$, any proper subset of
the remaining positions still consists of independent uniform draws.
Splitting these positions into two groups gives $\lambda |u_x|\le1$.
Write $\tau=1-\lambda$ and $\Delta_x=1-|u_x|^2$. If $\tau\le1/4$,
\begin{equation}\label{eq:defect}
 |u_x|^2\le1+4\tau,\qquad \sum_x|\Delta_x|\le8n\tau .
\end{equation}
The second inequality follows by summing the positive and negative
parts separately.

\subsection{The estimate}
Write $Z_H(u)=\prod_{x\notin H}\ov{u_x}$.
We call a family separated if
$|\E_x u_x\ov{u'_x}|\le1/2$ for distinct members.

\begin{proposition}\label[proposition]{prop:expansion}
For each $0<\xi<1$ there is an $\eps\in(0,1/4)$ with the following property
for all sufficiently large $n$. Every separated family of mean-zero
stationary directions with $\lambda\ge1-\eps$ extends to such a
family $\U$ of size at most $(1+\xi)n$ for which, simultaneously
for the sets $H$ above,
\begin{equation}\label{eq:expansion}
 \left|\frac{M_H(E)}{T_H}
       -e^{\beta-\dlt}\sum_{u\in\U}\lambda(u)^k Z_H(u)\right|
 \le \xi n .
\end{equation}
\end{proposition}

In asymptotic applications we send $\xi$ to zero in steps. For
$\xi=1/j$, $j\ge2$, take increasing thresholds on $n$, large
enough also that the directions we wish to prescribe qualify.
These will have $\lambda\to1$ uniformly. We can then use
$|\U|\le(1+o(1))n$ and error $o(n)$ in \eqref{eq:expansion}.

\begin{lemma}\label[lemma]{lem:ceiling}
Uniformly in $E$ and $H$ we have $M_H(E)=O(nT_H)$.
For $d\mid n$ we have
\[
                  M(E)\le(1+o(1))e^{-\dlt}nT_\varnothing .
\]
\end{lemma}

\begin{proof}
The first bound follows from \cref{prop:expansion} and
\[
 |Z_H(u)|\le \exp\left(\tfrac12\sum_{x\notin H}(|u_x|^2-1)\right)
           \le e^{s/2}.
\]
For a mean-zero direction in $\U$, the independent expectation of
$\prod_i u_{x_i}$ restricted to any one equality $x_i=x_j$ vanishes
by a remaining free letter. Two different equalities hold together
with probability $n^{-2}$. The amplitudes are bounded, so
\begin{equation}\label{eq:ceiling}
 \lambda=c_n\E_q\prod_i u_{x_i}+O(n^{-2})\le c_n+O(n^{-2}).
\end{equation}
The inequality uses real parts. To see it, split the positions into
two groups of size at most two and use Cauchy--Schwarz. On a
distinct pair, the mean of $|u_xu_y|^2$ is at most one since
$\E_x|u_x|^4\ge1$. In particular $\E_q\prod_i|u_{x_i}|\le1$.
For $H=\varnothing$, $|Z_H|\le1$ and $c_n^{n/d}\to e^{-\beta}$.
Substitution in \eqref{eq:expansion} proves the assertion.
\end{proof}

%% file: models.tex
\section{Equality in the counting bound}\label{sec:models}

\begin{lemma}\label[lemma]{lem:model}
For any of the three models $\G$ and for $H$ empty or a single
block of $\G$,
\begin{equation}\label{eq:model}
             M_H(\G)=(1+o(1)) e^{-\dlt}nT_H
\end{equation}
uniformly in $H$.
\end{lemma}

\begin{proof}
We will prescribe at least $n-1$ directions in \cref{prop:expansion}.
They will all have
\begin{equation}\label{eq:targets}
       \lambda=c_n+O(n^{-2}),\qquad Z_H=1+O(n^{-1}).
\end{equation}
In all three spaces the sum of the points is zero for the dimensions
under consideration.

\emph{The two affine systems.}
Take each nontrivial character $u$ of the additive group. The
directions have mean zero, modulus one and pairwise zero overlap.
Their products on any block and on all points are one. Translation
by $t$ preserves $w$ and multiplies the conditional expectation in
\eqref{eq:stationary} by $u_t^{d-1}=\ov{u_t}$. Thus the conditional
expectation is a multiple of $\ov{u_x}$, and multiplication by
$u_x$ and averaging identifies the multiplier as $\Lambda(u)$.
Inversion of all points gives reality. The calculation of the
repeated tuples in \eqref{eq:ceiling} gives
$\Lambda(u)=c_n+O(n^{-2})>0$, as desired.

\emph{The projective system.}
For each nontrivial character $\sigma$ of the binary group of order
$n+1$, set
\[
 b_*=\sqrt{\frac{n-1}{n+1}},\qquad
 u_x=\frac{\sigma(x)+1/n}{\sqrt{1-1/n^2}}
 =\begin{cases}
 1/b_* &\sigma(x)=1,\\
 -b_* &\sigma(x)=-1.
 \end{cases}
\]
On the nonzero points the two multiplicities are $(n-1)/2$
and $(n+1)/2$. The vectors have mean zero and mean square one.
Distinct vectors have overlap $-1/(n-1)$ by character orthogonality
before deleting zero. The number of negative signs is even, so
$Z_\varnothing=b_*$. The product on any block is $1+O(1/n)$.

To check stationarity, condition on the first point $x$ of an
ordered block. The two remaining signs have product $\sigma(x)$
and each has mean $(-1-\sigma(x))/(n-1)$. Thus their contribution
to the conditional expectation of the product of the two $u$-values
depends only on $\sigma(x)$. The same holds for the contribution of
repetitions, by permuting points of the same sign. The conditional
expectation has mean zero by the two-point marginal of $p$.
It is therefore proportional to $u_x$, with multiplier $\Lambda(u)$.
On expanding the product of the three numerators on a block,
the constant term is one and the three terms linear in $1/n$
have total expectation $-3/n^2$, since each pair of signs has
product the remaining sign. The other terms are $O(n^{-2})$.
Equation~\eqref{eq:ceiling} gives the claimed value and positivity
of $\Lambda(u)$.

In both arguments \eqref{eq:targets} gives $\lambda^k=e^{-\beta}+o(1)$.
Only $o(n)$ further directions can enter the sum, each contributing
$O(1)$. This proves \eqref{eq:model}.
\end{proof}

\begin{lemma}\label[lemma]{lem:saturation}
Let $E$ run through a sequence of systems of the orders in
\cref{thm:main}, with $n\to\infty$ and $M(E)\ge M(\G)$.
There are $(1-o(1))n$ functions $f\colon X\to\C$ of modulus one
such that distinct functions satisfy $|\E_x f(x)\ov{g(x)}|\le3/4$
and uniformly
\begin{equation}\label{eq:phase}
                 \E_q\left|\prod_{i=1}^d f(x_i)-1\right|^2=o(1/n).
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{eq:expansion} with $H=\varnothing$, multiply the sum
by $e^\beta$. Its real part is at least $(1-o(1))n$ by
\cref{lem:model}. It has at most $(1+o(1))n$ terms, each of
modulus at most $1+o(1)$ by \eqref{eq:ceiling}. Thus $(1-o(1))n$
terms have modulus $1+o(1)$ uniformly. Indeed, discard terms
whose deficit from the common upper bound exceeds the square root
of the mean deficit. On the retained directions both factors must
approach their bounds, so
\[
 |Z_\varnothing|=1-o(1),\qquad
 \lambda^k/c_n^k=1+o(1),\qquad \lambda=c_n+o(1/n).
\]
For the last implication take logarithms and use $k=n/d$.

Since $\log t\le t-1$ and $\sum_x|u_x|^2=n$,
\[
 \sum_x(|u_x|-1)^2\le-2\log |Z_\varnothing|=o(1).
\]
Hence $|u_x|=1+o(1)$ uniformly even pointwise.
The functions $f(x)=u_x/|u_x|$ retain the required separation.
Moreover
\[
 \E_q\prod_i|u_{x_i}|\left|\prod_i f(x_i)-1\right|^2
 =2\left(\E_q\prod_i|u_{x_i}|-\Re\E_q\prod_i u_{x_i}\right)
 =o(1/n)
\]
by \eqref{eq:ceiling} and the bound on the absolute product there.
Removing the weight proves \eqref{eq:phase}.
\end{proof}

%% file: reconstruction.tex
\section{Recovering the geometry}\label{sec:reconstruction}

The error scale in \eqref{eq:phase} will allow us to identify
\emph{every} point, including points lying in many exceptional
blocks. The first step is to find the group in which the labels lie.

\begin{proposition}\label[proposition]{prop:rigid}
Under the conclusion of \cref{lem:saturation}, for orders as in
\cref{thm:main}, we may label the points by those of the corresponding
model so that all but $o(n^{d-2})$ blocks of $E$ have sum zero.
\end{proposition}

Let $S$ be the set of functions in \cref{lem:saturation}.
A word is a product of a bounded number of members of $S$ and their
conjugates, including the empty product. By telescoping and
Cauchy--Schwarz, \eqref{eq:phase} holds for each such word. All
errors below are uniform for bounded length. It suffices to compare
words of length at most twelve, using the product estimate up to length
twenty-four.

\subsection{Separation up to a constant phase}

\begin{lemma}\label[lemma]{lem:two}
Let $r=|\E_x f(x)\ov{g(x)}|$ for two words $f,g$.
Uniformly for words of bounded length, we have
\[
 r=o(n^{-1/2})\quad\text{if }r\le1/2,\qquad
 \min_{|z|=1}\sum_{x\in X}|f(x)-zg(x)|^2=o(1)
 \quad\text{if }r>1/2 .
\]
\end{lemma}

\begin{proof}
Put $w=f\ov g$, $\mu=\E w$, $r=|\mu|$, $v=1-r^2$ and
$Y=\prod_{i=2}^d w(x_i)$. Equation~\eqref{eq:phase} gives
\[
             \norm{Y-\ov{w(x_1)}}_{L^2(q)}=o(n^{-1/2}).
\]
Changing to independent draws of the last $d-1$ letters costs
$O(1/n)$ for a bounded function, so $|\mu^{d-1}-\ov\mu|=o(n^{-1/2})$.
If $r\le1/2$, the left side is at least $r-r^{d-1}\ge r/2$.

Now suppose $r>1/2$. We need a more accurate comparison for the
second moment. Under the independent law,
\[
 W=\E_{\rm ind}|Y-\ov\mu|^2
   =1+r^2-2\Re\mu^d\ge 1+r^2-2r^3\ge(1+r^2)v .
\]
On conditioning on one specified equality of two letters, each
letter is still uniform. Telescoping the product about $\mu^{d-1}$
bounds the conditional second moment by
$2(d-1)^2v+2|\mu^{d-1}-\ov\mu|^2=O(W)$, by the preceding inequality
and Jensen's inequality. Subtracting collisions therefore gives
\[
 (1-O(1/n))(1+r^2)v\le \E_q|Y-\ov\mu|^2
                   \le\big(\sqrt v+o(n^{-1/2})\big)^2 .
\]
The coefficient of $v$ on the left is at least $6/5$ for large $n$.
Taking square roots gives $v=o(1/n)$. The minimum in the lemma
is $2n(1-r)$.
\end{proof}

Define $f\sim g$ by $|\E f\ov g|>1/2$. For large $n$ this is
an equivalence relation, by the triangle inequality for the square root
of the minimum in \cref{lem:two}. It is preserved by conjugation and
multiplication by a common word, and hence by termwise multiplication
whenever the words being compared have the indicated lengths.
Distinct members of $S$ are inequivalent.

\subsection{The group of quotients}
Consider $J$ pairwise inequivalent words as unit vectors with
the normalized inner product. Their Gram matrix has trace $J$,
rank at most $n$ and squared Hilbert--Schmidt norm at most
$J+o(J^2/n)$ by \cref{lem:two}. Cauchy--Schwarz on the nonzero
eigenvalues gives $J^2/n\le J+o(J^2/n)$, so $J\le(1+o(1))n$.
For any word $w$ of length at most four, $wS$ and $S$ must meet
modulo equivalence. Thus $w$ is equivalent to a quotient of two
members of $S$.

Take the equivalence classes of $S/S$, with the product induced
by multiplication of functions. The preceding argument gives
closure. Compatibility gives independence of representatives.
The two ways of multiplying three quotients give representatives
equivalent to the same word of length six, proving associativity.
The constant one gives the identity, and conjugation gives inverses.
Write the resulting abelian group $B$ additively. For $f_0\in S$
the quotients $S/f_0$ give $|S|$ distinct classes, so
$Q=|B|=(1+o(1))n$. Choose representatives $s_g$ for $g\in B$.
For $g\ne0$ we have $|\E_x s_g(x)|=o(n^{-1/2})$. Also there are
constants $|c_{gh}|=1$ such that, uniformly in $g,h$,
\begin{equation}\label{eq:projective}
        \sum_x|s_{g+h}(x)-c_{gh}s_g(x)s_h(x)|^2=o(1).
\end{equation}

\subsection{Labelling all the points at once}
Let $A=\widehat B$ be the character group, written additively,
and write $\chi_g(a)=a(g)$ for $a\in A$. By averaging, choose
$x_0$ where the squared error in \eqref{eq:projective}, averaged
over $g,h$, is $o(1/n)$. Dividing out the phases at this one point
removes the constants $c_{gh}$. More precisely, for
$r_x(g)=s_g(x)/s_g(x_0)$,
\[
 \E_{x,g,h}|r_x(g+h)-r_x(g)r_x(h)|^2=o(1/n),
\]
since the squared difference is at most twice the sum of the two
squared errors at $x$ and $x_0$.

For any $r\colon B\to\C$ of modulus one, put
$\widehat r(a)=\E_g r(g)\ov{a(g)}$. Orthogonality gives
\[
 \Re\E_{g,h}r(g)r(h)\ov{r(g+h)}
 =\sum_{a\in A}|\widehat r(a)|^2\Re\widehat r(a)
 \le\max_{a\in A}\Re\widehat r(a).
\]
Here the weights sum to one. Thus the mean squared distance to
a maximizing character is at most the mean squared failure of
multiplicativity. Choosing this character for each $x$ gives a map
$a\colon X\to A$. With $\gamma_g=s_g(x_0)$ we have
\begin{equation}\label{eq:labels}
           \E_{x,g}|s_g(x)-\gamma_g\chi_g(a(x))|^2=o(1/n).
\end{equation}
Using the uniform one-point marginals in \eqref{eq:phase}, we may
replace the $d$ values of $s_g$ by these approximations in mean
square over $g$ and an ordered block $e$. We obtain
\[
       \E_{e,g}\left|\gamma_g^d\chi_g\Big(\sum_{x\in e}a(x)\Big)-1\right|^2
       =o(1/n).
\]
Fix a block whose mean error over $g$ is at most this average and
write $C$ for its label sum. Subtract the corresponding expressions.
Two distinct characters on $B$ have mean squared distance two, so
\begin{equation}\label{eq:bad}
                 \Prob_{e\sim q}\Big(\sum_{x\in e}a(x)\ne C\Big)=o(1/n).
\end{equation}
Call the blocks in this event bad. There are $\binom{n}{d-1}/d$
blocks in all and only $o(n^{d-2})$ bad ones.

\subsection{No two points receive the same label}
Let $N_y=|a^{-1}(y)|$. We have
\[
 \sum_{g\ne0}|\E_x\chi_g(a(x))|^2
 \le 2\sum_{g\ne0}|\E_x s_g(x)|^2+
       2Q\E_{x,g}|s_g(x)-\gamma_g\chi_g(a(x))|^2=o(1).
\]
Orthogonality gives $Q\sum_y N_y^2=(1+o(1))n^2$. Since $Q\sim n$,
$\sum_y N_y(N_y-1)=o(n)$. Only $o(n)$ points have a repeated label.

Suppose two distinct points $v,w$ share a label. For a $(d-2)$-set
$U$ avoiding both, complete $U\cup\{v\}$ and $U\cup\{w\}$ to blocks.
For all but $o(n^{d-2})$ choices both are good, since a bad block
accounts for boundedly many choices. Also the first completion point
has a unique label for all but $o(n^{d-2})$ choices. Indeed, for
a specified last point $y$, there are at most $\binom{n-2}{d-3}$
choices, since $v,y$ and another $d-3$ points determine the block.
Take a $U$ meeting both requirements. The two completion points
have the same label and hence coincide at some $y$ distinct from
$v,w$. Now $U\cup\{y\}$ has two completions, a contradiction.

\subsection{Recovering the full point set}
We use the following observation on triples. Suppose $Y\subset A$,
$|Y|\sim|A|\sim n$, and a Steiner triple system on $Y$ has sum $D$
on all but $o(n)$ blocks. If $u\in A\setminus Y$, then for all
but $o(n)$ points $x\in Y$ we have $y=D-u-x\in Y$. When $y\ne x$,
the pair $(x,y)$ must be in an exceptional block, since the predicted
completion is missing. Each exceptional block accounts for just six
ordered pairs. Thus $2x=D-u$ for almost every $x\in A$. A fibre
of a homomorphism containing more than half the group is the whole
group. Hence $2A=0$ and $u=D$. This applies to every missing
element, so $Y=A\setminus\{D\}$.

If $Y=A$, take $y=D-2x$. A distinct pair $(x,y)$ of this form
would predict $x$ as completion and must again be exceptional.
Thus $3x=D$ for almost every $x$, giving $3A=0$ and $D=0$.

\begin{proof}[Conclusion of the proof of \cref{prop:rigid}]
For triples apply the observation with $Y=a(X)$ and $D=C$.
If there is a missing point, translate $D$ to zero. The sum on
good blocks becomes $C-3D=0$ since $2A=0$. The binary dimension
is even since $3\mid n$. With no missing point we get the ternary
space. In both cases the group is a vector space over the indicated
field by integer multiplication, and the order determines which
case occurs.

For quadruples choose a point $v$ in $o(n)$ bad blocks, possible
by averaging \eqref{eq:bad}. Removing $v$ from the blocks through
it gives a Steiner triple system on $Y=a(X)\setminus\{a(v)\}$
with sum $D=C-a(v)$ except on $o(n)$ blocks. The missing point
$a(v)$ forces $2A=0$, $a(v)=C-a(v)$ and $a(X)=A$. Hence $C=0$,
as required.
\end{proof}

%% file: comparison.tex
\section{Why any remaining change costs classes}\label{sec:comparison}

\begin{proof}[Proof of \cref{thm:main} given \cref{prop:expansion}]
The asymptotics follow from \cref{lem:model}.
If the assertion about the maximizers fails at arbitrarily large
orders, take a sequence of competitors $E$ not isomorphic to $\G$ with
$M(E)\ge M(\G)$. Pass to one of the families. By
\cref{lem:saturation,prop:rigid} we can relabel $E$ so that
\[
           0<t=|\G\setminus E|=|E\setminus\G|=o(n^{d-2}),
\]
where the two differences have the same size since both systems
have $\binom{n}{d-1}/d$ blocks. Put $k=n/d$.

A class of $\G$ is lost if it contains at least one of the $t$
removed blocks. By \cref{lem:model} the sum of the numbers of
classes containing each such block is
\begin{equation}\label{eq:linear}
       (1+o(1))t\,\frac{b_d k}{(n)_d} M(\G).
\end{equation}
Only disjoint pairs can occur in the same class. By
\cref{lem:ceiling,lem:model} with $2d$ and zero deleted points,
respectively, the sum of double incidences is at most
\begin{equation}\label{eq:quadratic}
 O\left(t^2\frac{b_d^2(k)_2}{(n)_{2d}}M(\G)\right)
             =O\left(t^2n^{4-2d}M(\G)\right).
\end{equation}
Subtracting double incidences from single incidences gives a
lower bound on the loss.

Now every block of $E\setminus\G$ has nonzero sum, whereas the sum
of all the points is zero. A new class must therefore contain at
least \emph{two} added blocks. Summing over pairs and applying
\cref{lem:ceiling} to $E$ gives the same bound \eqref{eq:quadratic}
on the gain. But $b_d k/(n)_d$ equals $2/(n-1)$ for triples and
$6/((n-1)(n-2))$ for quadruples. Thus \eqref{eq:quadratic} is
$o(1)$ times \eqref{eq:linear}. This contradicts $M(E)\ge M(\G)$.
\end{proof}

It remains to prove \cref{prop:expansion}. The comparison needs uniform
estimates after deleting one or two blocks. The proposition gives
them with a single set of directions for all deletions of at most
eight points.

%% file: directions.tex
\section{Separating the directions}\label{sec:directions}

We give the coefficient argument for \cref{prop:expansion}.
The choice of directions and the Gaussian localization follow
\cite{steiner}. We spell them out to allow zero
free points, both block sizes, and the prescribed family of
directions used in \cref{lem:model}.

\subsection{Euclidean coordinates and the coefficient}
Use $\ip v z=\sum_x\ov{v_x} z_x$ and the associated Euclidean norm.
Put $c=n^{-1/2}\bOne$ and define
\[
 T(z_1,\ldots,z_d)=n^{-d/2}\sum_{x\in X^d}w(x)\prod_{i=1}^d z_i(x_i),
 \qquad F(z)=T(z,\ldots,z)=\Lambda(\sqrt n\,z).
\]
Every flattening of $T$ into two nonempty groups of positions
has operator norm at most one. Indeed, the unscaled nonnegative
matrix of size $a\times b$ has row sums $b$ and column sums $a$
by the line sums. Cauchy--Schwarz in each row gives the bound
since $ab=n^d$. In particular $|F(z)|\le\norm z^d$.

The unit vectors $v=u/\sqrt n$ corresponding to
\eqref{eq:stationary} will be called axes. Their defining equation is
\begin{equation}\label{eq:axis}
             F(v)=\lambda>0,\qquad
             T(y,v,\ldots,v)=\lambda\ip v y\quad (y\in\C^X).
\end{equation}
The constant axis $c$ has $\lambda=1$.
For homogeneous polynomials of degree $m$ define
\begin{equation}\label{eq:pairing}
 \pair{G}{P}=\frac1{m!}\sum_{\gamma}\gamma!\,G_\gamma\ov{P_\gamma}
 =\frac1{\pi^n m!}\int_{\C^X}G(z)\ov{P(z)} e^{-\norm z^2}\dd z .
\end{equation}
Here the subscripts denote coefficients, $\gamma!=\prod_x\gamma_x!$,
and $\dd z$ is Lebesgue measure. The equality follows by integrating
one coordinate at a time. In particular the pairing is unitarily
invariant. With $m=dk=n-|H|$ and $Q_H(z)=\prod_{x\notin H}\sqrt n\,z_x$,
we obtain
\begin{equation}\label{eq:read}
                     \pair{F^k}{Q_H}=M_H(E)/T_H .
\end{equation}
Only distinct letters occur in the test. Each partition has
$k!$ orders and $(d!)^k$ orders within its blocks. The factors
of $\sqrt n$ cancel, giving $k!b_d^k/m!$ per partition.

\subsection{A cover containing prescribed axes}
\begin{lemma}\label[lemma]{lem:cover}
Let $0<\xi<1$. Choose $0<b<1/4$ and $0<\eps<1/4$ such that
\[
 4\sqrt{2\eps}\le b,\qquad (1+\xi)((1-\eps)^4-b^2)\ge1.
\]
Any family of axes containing $c$, with $\lambda\ge1-\eps$ and
pairwise overlaps $|\ip v{v'}|\le1/2$, can be extended to a family
$\cV$ of such axes of size at most $(1+\xi)n$. The pairwise
overlaps in $\cV$ are at most $b$ and every axis other than $c$
is orthogonal to $c$. If $\norm z=1$ and $|F(z)|\ge1-\eps$, some
$v\in\cV$ satisfies $1-|\ip v z|\le4b$.
\end{lemma}

\begin{proof}
For $x=(i,y)$, with $y$ a tuple of $d-1$ letters, put
\[
 P_v(x)=\frac{\sqrt{w(x)}}{n^{(d-1)/2}}\,v_i,\qquad
 R_v(x)=\frac{\sqrt{w(x)}}{\sqrt n}\,\ov{\prod_{j=1}^{d-1}v_{y_j}} .
\]
The two proper marginals give
\[
 \ip{P_z}{P_v}=\ip z v,\quad
 \ip{R_z}{R_v}=\ov{\ip z v}^{\,d-1},\quad
 \ip{R_v}{P_z}=T(z,v,\ldots,v).
\]
For a unit vector with $|F(v)|\ge1-\eps$, rotate to make $F(v)$
positive. Then $\norm{P_v-R_v}^2\le2\eps$. For two such vectors,
comparing the two inner products gives, with $t=|\ip z v|$,
\[
                 t(1-t)\le t-t^{d-1}\le2\sqrt{2\eps}.
\]
Thus $t\le b$ or $1-t\le b$.

Given $z$ as in the lemma, maximize $|F|$ over the compact cap
$\norm v=1$, $|\ip z v|\ge1/2$. By the dichotomy a maximizer lies
in its relative interior. Rotate it as above, and differentiate
the real part of $F((v+ty)/\norm{v+ty})$ at $t=0$ for real $t$.
Symmetry gives the real part of \eqref{eq:axis}. Replacing $y$
by $\ii y$ gives the imaginary part.

Take $J$ axes with pairwise overlaps at most $1/2$, hence at most
$b$, and $\lambda\ge1-\eps$. Write $G=\sum_{v,v'}|\ip v{v'}|^2$.
By \eqref{eq:axis}, $R_v-\lambda_vP_v$ is orthogonal to the range
of $P$. The Gram matrix of the $R_v$ therefore dominates that of
the $\lambda_vP_v$ in positive semidefinite order. Taking traces
of squares preserves the inequality since the trace of the product
of two positive semidefinite matrices is nonnegative. Hence
\[
 (1-\eps)^4G\le\sum_{v,v'}|\ip v{v'}|^{2(d-1)}\le J+b^2G,\qquad
                   J^2\le nG.
\]
The last bound uses the Gram matrix of the $v$, of rank at most $n$.
This proves $J\le(1+\xi)n$.

Choose an extension of maximum cardinality. Each cap maximizer
is selected or has overlap greater than $1/2$ with some selected
axis, hence at least $1-b$. Applied twice, the triangle inequality
for $\sqrt{2-2|\ip z v|}$, the distance after optimal rotation,
gives the cover. Finally for $\mu=\ip c v$, \eqref{eq:axis} and
the line sums give $\lambda\ov\mu=\mu^{d-1}$. This forces
$\mu=0$ for $|\mu|\le1/2$.
\end{proof}

\subsection{Sectors}
Fix $0<\alpha\le1/100$ and put $l=\lfloor\alpha n\rfloor$.
For a unit vector $v$ write $z=y+x$, where
$y=v\ip v z$ and $x\perp v$. Let $\Pi_v P$ keep the terms of
degree at most $l$ in $t$ in $P(y+tx)$, evaluated at $t=1$.
These degrees, called transverse degrees, are mutually orthogonal
for \eqref{eq:pairing} by rotating $v^\perp$. Thus the projection
can be applied to either argument.

\begin{lemma}\label[lemma]{lem:sectors}
Choose $b\le\alpha/256$ and the family in \cref{lem:cover}.
For fixed parameters, uniformly in the system and $H$,
\begin{equation}\label{eq:sectors}
 \pair{F^k}{Q_H}=\sum_{v\in\cV}\pair{\Pi_v(F^k)}{Q_H}+o(1).
\end{equation}
\end{lemma}

The proof is in \cref{sec:localization}. Projections belonging to
different axes need not be orthogonal. We next show that the
constant axis contributes $O(1)$ and that each other sector gives
\[
           \pair{\Pi_v(F^k)}{Q_H}
            =e^{\beta-\dlt}\lambda^k Z_H(u)+o(1).
\]
The error must be uniform because there can be order $n$ terms.

%% file: rows.tex
\section{Reading one sector}\label{sec:rows}

Fix an axis $v$ as above. Write $u=\sqrt n\,v$, $Y_x=\sqrt n\,z_x$
and $A=\ip v z=n^{-1}\sum_x\ov{u_x}Y_x$. We use either
$\E u=0$ or $u=\bOne$. No lower bound on $|u_x|$ will be needed.

\subsection{Centred coefficients}
Expand $Y=Au+(Y-Au)$. The linear term in $Y-Au$ vanishes by
\eqref{eq:stationary}, giving
\begin{equation}\label{eq:centred}
 F(z)=\lambda A^d+\sum_{a=2}^d A^{d-a} n^{-a}
        \sum_{\mathbf x\in X^a} B_a(\mathbf x)\prod_{i=1}^a Y_{x_i}.
\end{equation}
To obtain $B_a$, average $w$ in $d-a$ positions against the
corresponding factors of $u$ with uniform measure and multiply by
$\binom da$. On each remaining position apply
\[
                  b(x)\longmapsto b(x)-\ov{u_x}\E_y u_y b(y).
\]
Thus $B_a$ is symmetric and its contraction against $u$ in any
position vanishes. We have $B_a=O(1)$ for $a<d$ and $B_d=w+O(1)$.
Indeed each nontrivial projection term averages at least one
position of $w$ and all amplitude factors are bounded.

For $B(x,y)=\E_p[\prod_{i=3}^d u_{x_i}\mid x_1=x,x_2=y]$ we have
\[
                 B_2(x,y)=C_d(B(x,y)-\lambda\ov{u_xu_y}).
\]
By Jensen, $\E_{x,y}|B(x,y)|^2\le1$, using the proper marginal
on the remaining positions. Its component on
$\ov u\otimes\ov u$ has coefficient $\lambda$. Hence
\begin{equation}\label{eq:second}
 \E_{x,y}|B_2(x,y)|^2=O(\tau),\qquad
 B_2(x,x)=-C_d\lambda\ov{u_x}^2\quad\text{if }\E u=0.
\end{equation}
The second identity follows since $B(x,x)=(\E u)^{d-2}$.
For the constant direction $B_2$ vanishes identically.

\subsection{Ordered rows}
A row of length $a$ is an ordered word of $a$ letters of $X$,
where $2\le a\le d$. Give it weight
\[
       z_0^a t_a(\mathbf x),\qquad
       t_a(\mathbf x)=n^{1-a}B_a(\mathbf x),
\]
where $z_0$ is a formal variable. For disjoint $H,S\subset X$
let $X_j(H,S)$ be the sum over \emph{sets} of $j$ rows with all
letters distinct across and within rows, avoiding $H$ and covering $S$.
Each summand is the product of the row weights times $\ov{u_x}$
for each letter $x$ outside $H$ left uncovered. In particular
$X_0(H,\varnothing)=Z_H(u)$. Negative indices give zero.

In the $Y$-variables the test $Q_H$ reads the coefficient of
$\prod_{x\notin H}Y_x$, multiplied by $n^m/m!$.
Let $R_a(Y)=n^{-a}\sum_{\mathbf x\in X^a}B_a(\mathbf x)
\prod_iY_{x_i}$. The zero contractions give
$R_a(Au+t(Y-Au))=t^aR_a(Y)$. Thus it is the full sum
$R_a$ in \eqref{eq:centred} that has transverse degree $a$.
We apply the degree cutoff to products of these sums before
expanding them into individual words. This gives
\begin{equation}\label{eq:orders}
 \pair{\Pi_v(F^k)}{Q_H}
 =\sum_{j=0}^k\frac{(k)_j}{n^j}\lambda^{k-j}
       \sum_{r=0}^{l}\frac{n^r}{(m)_r}
                 [z_0^r]X_j(H,\varnothing).
\end{equation}
Indeed, there are $(k)_j$ placements of the $j$ rows in the
$k$ factors. The remaining $m-r$ letters come from $A^{m-r}$
and supply $(m-r)!/n^{m-r}$ times their conjugated amplitudes.
This accounts also for the factor $n^{-j}$ in \eqref{eq:orders}.

\subsection{Two recurrences}
For functions of disjoint pairs write $H+y=H\cup\{y\}$,
$S-y=S\setminus\{y\}$ and put
\[
 N_y f(H,S)=
 \begin{cases}
 0& y\in H,\\
 f(H+y,S-y)&y\notin H,
 \end{cases}
 \qquad D_y=N_y-u_y I.
\]
The $N_y$ commute and $N_y^2=0$. For a word $\mathbf y$ put
$D_{\mathbf y}=\prod_i D_{y_i}$. Either distinguish a row or,
if $x\in S$, remove the unique row covering $x$. For $j\ge1$ this gives
\begin{align}
 jX_j(H,\varnothing)
 &=\sum_{a=2}^d z_0^a\!\!\sum_{\mathbf y\in X^a} t_a(\mathbf y)
     (D_{\mathbf y}X_{j-1})(H,\varnothing),\label{eq:free}\\
 X_j(H,S)
 &=\sum_{a=2}^d az_0^a\!\!\sum_{\mathbf y\in X^{a-1}} t_a(x,\mathbf y)
     (D_{\mathbf y}X_{j-1})(H+x,S-x).\label{eq:pin}
\end{align}
Indeed, these identities first hold with $N$ in place of $D$.
The factor $a$ counts the positions of $x$. The sums are over
\emph{unrestricted} words, since the shifts themselves kill
repetitions and forbidden letters. Replacing $N$ by $D$ is now
valid since every extra summand contains a zero contraction.

If $y\notin H\cup S$, splitting according as $y$ is covered or
uncovered gives
\begin{equation}\label{eq:fresh}
 (D_y X_j)(H,S)=\Delta_y X_j(H+y,S)-u_y X_j(H,S+y).
\end{equation}
For a repeated letter we may always use $N_y^2=0$. In particular
\begin{equation}\label{eq:double}
                     D_y^2=-u_y^2I-2u_yD_y.
\end{equation}
In products of operators these rules can be used one distinct
letter at a time, since changes to the status of one letter do
not affect any other letter.

%% file: bounds.tex
\section{A summable bound for the orders}\label{sec:bounds}

We need a bound even when $j$ grows with $n$. We use the sum of
the absolute values of the coefficients as the norm of a polynomial
in $z_0$. All estimates in this section apply to both kinds of axis.

For $b<a$ prescribed positions, the sum of $|t_a|$ over all other
positions is $O(n^{1-b})$ by the proper marginals and the bounds
after \eqref{eq:centred}. The same holds for $b=a$ if $a<d$.
A specified row of length $d$ has weight $O(n^{2-d})$, improved
to $O(n^{1-d})$ on a repetition. Thus for \emph{every} row with
a repetition the bound is $O(n^{1-a})$. In particular two prescribed
positions always cost $O(1/n)$ in total mass.

For a large constant $L$ put
\[
  \rho(x)=\frac1n\sum_y |B_2(x,y)|,\qquad
  g_x=1+L\rho(x),\qquad 1\le g_x\le G,
\]
where $G$ is a common bound depending only on $L,d$.
By \eqref{eq:second} and the pointwise bound on $B_2$,
\begin{equation}\label{eq:rho}
  \E_y\rho(y)=O(\sqrt\tau),\qquad
  \frac1n\sum_y |B_2(x,y)|g_y\le g_x/L+O(L\sqrt\tau).
\end{equation}

\begin{lemma}\label[lemma]{lem:major}
Fix $0<q_0<2^{-2d}$ and $0<\sigma<1/(8d)$. There are constants
$L,C_0,C_1,C_2\ge1$, $0<p_0<1$ and $\eta>0$ such that the
following holds for all large $n$. Write
\[
 s'=|S|,\quad T_*=|H|+s'+dj+n\tau,\quad
 R=\frac{C_1+C_2T_*}{n},\qquad V=C_0+\sigma T_*.
\]
If $T_*\le\eta n$, then $R\le1$ and
\begin{equation}\label{eq:major}
 \norm{X_j(H,S)}
 \le q_0^j e^{|H|/2}p_0^{s'}
       \Big(\prod_{x\in S} g_x\Big) R^{b(s')}\err_j(V),
 \quad b(s')=\min(2,\lceil s'/d\rceil),\quad
 \err_j(V)=\sum_{i=0}^j V^i/i! .
\end{equation}
\end{lemma}

\begin{proof}
Use induction on $j$, the initial case following from
$|Z_H|\le e^{|H|/2}$. In either recurrence $|H|+|S|$ increases
by at most $d$, so we may use the parent values of $T_*,V,R$
to bound the terms of order $j-1$. The exponential in $|H|$
costs at most $e^{d/2}$ in the comparison. Group letters by value.
On repeated letters and those already in $H$ or $S$ use the
definition of $D_y$ and $N_y^2=0$. On each remaining letter use
\eqref{eq:fresh}. The number of terms per word and the amplitude
factors are bounded in terms of $d$. In the following comparisons
$K_d$ and $K_G$ denote constants depending only on $d$ and on
$(G,d)$ respectively, which may increase from line to line.

\emph{A row through a required point.}
In \eqref{eq:pin} compare with the right side of \eqref{eq:major},
leaving out the cost $q_0^{-1}$ and using $\err_{j-1}\le\err_j$.
The resulting ratio is bounded by
\begin{equation}\label{eq:ratioPin}
 K_G p_0^{-d}\left(\frac{2d+1}{C_1}+\eta+\frac1n\right)
 +\frac{K_G}{p_0 C_2}+K_G p_0
 +K_d\left(\frac1L+L\sqrt\eta\right).
\end{equation}
To verify this bound, first consider rows with a repetition or a
hit on $S-x$. Their mass is $O((s'+1)/n)$, since $x$ is fixed.
At most $d$ requirements disappear. Thus the loss is at most one
power of $R$, and this loss is possible only for $s'\le2d$.
Pay for it by $R^{-1}\le n/C_1$. For larger $s'$ use
$s'\le\eta n$. Removed factors $g_y$ have inverses at most one.

Otherwise a hit on $H$, or a factor $\Delta_y$ in the expansion,
costs $O((|H|+\sum_y|\Delta_y|)/n)=O(T_*/n)$ in mass by the
two-position bound. Only $x$ can disappear from the original
requirements. This gives a ratio at most $K_G T_*/(np_0R)$.

Finally, if every other letter becomes required, the new number
of requirements is $s'+a-2$. For $a\ge3$ this gains a factor $p_0$.
For $a=2$ the individual weights give exactly $g_y/g_x$.
Use \eqref{eq:rho} divided by $g_x$. In particular, the constant in
the last term of \eqref{eq:ratioPin} is independent of $G$.

\emph{An unrestricted row.}
For \eqref{eq:free}, factor out
$q_0^{j-1}e^{|H|/2}\err_{j-1}(V)$. Repetitions cost $O_G(1)$,
by counting $O(n^{a-1})$ words. In a row without repetitions
call a position constrained if it is in $H$ or has supplied a
factor $\Delta_y$. Each other position becomes required.
With no constraint, at least two requirements are created and
the bound is $O_G(np_0^2R)$. With a constraint and at least one
requirement left, the bound is $O_G(T_* R)$, by the one-position
bound. If no requirements remain there are at least two
constraints. The two-position bound gives
\[
             O_d\left(\frac1n
                  \Big(|H|+\sum_y|\Delta_y|\Big)^2\right)
                    =O_d(T_*^2/n).
\]
Since $V\err_{j-1}(V)\le j\err_j(V)$, it suffices to have
\begin{equation}\label{eq:ratioFree}
 K_G\big(1+p_0^2 C_1+(p_0^2 C_2+R+T_*/n)T_*\big)
             \le q_0(C_0+\sigma T_*).
\end{equation}

\emph{Choosing the constants.}
Make \eqref{eq:ratioPin} at most $q_0$ and impose
\eqref{eq:ratioFree} as follows. First choose $L$ so that
$K_d/L<q_0/10$. This fixes $G$. Choose $D$ with $K_G/D<q_0/10$
and set $C_2=D/p_0$. Choose $p_0$ sufficiently small that
$K_Gp_0<q_0/10$ and $K_G Dp_0<q_0\sigma/4$. Next take $C_1$
large for \eqref{eq:ratioPin}, then $C_0$ large for the constant
term of \eqref{eq:ratioFree}. At this point
$R\le C_1/n+C_2\eta$. Taking $\eta$ small and then $n$ large
makes all remaining terms small enough, with $R\le1$.
This closes the induction.
\end{proof}

\begin{corollary}\label[corollary]{cor:tail}
There are fixed $\alpha>0$ and $t_0>0$ such that if
$\tau\le t_0$ and $|H|\le8$, then the $j$th summand of
\eqref{eq:orders} is bounded in modulus by
\[
             C(2^d q_0 e^{d\sigma})^j \exp(-n\tau/(4d)).
\]
In particular every sector is $O(1)$.
\end{corollary}

\begin{proof}
Take $\alpha\le\min(1/100,\eta/(2d),1/(2d))$ and
$t_0\le\min(\eta/4,1/4)$. Only $2j\le l$ contribute.
Thus $T_*\le\eta n$, $k-j\ge n/(2d)$ for large $n$, and
$n^r/(m)_r\le2^r$ for $r\le l$. The nonzero coefficients have
$r\le dj$. Apply \eqref{eq:major} with $S=\varnothing$ and use
$(k)_j/n^j\le1$, $\lambda^{k-j}\le e^{-(k-j)\tau}$ and
$\err_j(V)\le e^V$. The geometric ratio is strictly below one.
\end{proof}

%% file: evaluation.tex
\section{The coefficient at a fixed order}\label{sec:evaluation}

For the rest of the computation take a mean-zero direction.
First keep $j,|H|,|S|,n\tau$ bounded. All error estimates for
polynomials refer to the coefficient norm of \cref{sec:bounds}.
Equation~\eqref{eq:major} gives
\[
 X_j(H,S)=
 \begin{cases}
 O(1)& |S|=0,\\
 O(n^{-1})& 1\le |S|\le d,\\
 O(n^{-2})& |S|>d .
 \end{cases}
\]
We need to know when the middle bound can contribute at leading order.

\begin{lemma}\label[lemma]{lem:pinned}
If $|S|=d$ and $\mathbf s$ is any ordering of $S$, then
\begin{align}
 X_j(H,S)&=d!\,z_0^d t_d(\mathbf s)X_{j-1}(H\cup S,\varnothing)
       +O\left(n^{-2}+\frac1n\sum_{x\in S}\rho(x)\right).
       \label{eq:full}
\end{align}
If $d=4$ and $|S|=3$, then
\begin{equation}\label{eq:three}
 X_j(H,S)=O\left(n^{-3/2}+\frac1n\sum_{x\in S}\rho(x)\right).
\end{equation}
\end{lemma}

\begin{proof}
Both assertions are immediate for $j=0$. In \eqref{eq:pin}
choose $x\in S$. To leave no requirement when $|S|=d$, the other
positions must use all letters of $S-x$ with their $N_y$ terms.
This gives the first term in \eqref{eq:full}, including the factor $d!$.
Among terms leaving a requirement, a repetition, a hit on $H$ or
$S-x$, or a factor $\Delta_y$ costs $O(1/n)$ in mass and another
$O(1/n)$ from the remaining requirement. Without these events, a
row of length at least three leaves more than $d$ requirements.
A row of length two has mass $\rho(x)$. This proves \eqref{eq:full}.

For $d=4$ and $|S|=3$, terms leaving no requirement prescribe
three positions, costing $O(n^{-2})$ by the bounds on $t_3,t_4$.
The same estimates as above handle terms leaving a requirement
except for an unrestricted choice of two new required letters
in a row of length three. This leaves four requirements.
Apply \eqref{eq:full} to them. Now $t_4=O(n^{-2})$ even on a block.
The two old letters cost their $\rho$ terms in \eqref{eq:three}.
For each new letter $y$, its mass with $x$ fixed is $O(1/n)$,
so its contribution is $O(n^{-2}\sum_y\rho(y))=O(n^{-3/2})$
by \eqref{eq:rho}.
\end{proof}

\begin{lemma}\label[lemma]{lem:fixed}
Uniformly for bounded $j,|H|,n\tau$ we have
\[
              X_j(H,\varnothing)=Z_H(u)P_j(z_0)+o(1),
\]
where $P_{-1}=0$, $P_0=1$, and for $j\ge1$,
\begin{equation}\label{eq:scalar}
 jP_j=C_d z_0^2 P_{j-1}-6\ind_{d=3}z_0^6P_{j-2}.
\end{equation}
\end{lemma}

\begin{proof}
We induct on $j$ for every fixed bound on $|H|$, allowing
a larger bound at smaller orders. The case $j=0$ is exact.
We examine \eqref{eq:free}.

\emph{Equal pairs.}
For a length-two row $(y,y)$ use \eqref{eq:double}.
The term $-2u_yD_y$ costs $o(1)$ in total. Indeed the weight is
$O(1/n)$, so $y\in H$ costs $O(1/n)$. Outside $H$, use
\eqref{eq:fresh} with $\sum_y|\Delta_y|=O(1)$ and the bound
$O(1/n)$ for a nonempty requirement. By \eqref{eq:second}
the term $-u_y^2I$ gives
\[
       C_d z_0^2\lambda\left(\frac1n\sum_y|u_y|^4\right)
                    X_{j-1}(H,\varnothing).
\]
The mean in parentheses is $1+O(\tau)$ by \eqref{eq:defect}.

\emph{Longer rows with repetitions.}
Rows of length $a\ge3$ with at most $a-2$ distinct letters have
total mass $O(1/n)$. With $a-1$ distinct letters there is a letter
occurring exactly once. If it lies in $H$ or gives $\Delta_y$, the
pointwise bound $O(n^{1-a})$ on the weight gives $O(1/n)$
after summation. Otherwise it leaves a requirement, and the total
mass before this saving is $O(1)$.

\emph{Distinct letters.}
A constraint as in the proof of \cref{lem:major} costs $O(1/n)$
overall, since $T_*=O(1)$ and $R=O(1/n)$. If every letter becomes
required, rows of length two cost $O(n^{-1}\sum_x\rho(x))=o(1)$.
For the longer rows use \cref{lem:pinned}. Its errors sum to $o(1)$,
since the total mass is $O(n)$ and the mass at a fixed letter is
$O(1)$. For $d=4$ the leading term of \eqref{eq:full} also gives
only $O(1/n)$.

\emph{The double triple.}
For $d=3$ the surviving term of \eqref{eq:full} gives
\begin{equation}\label{eq:triples}
 -6z_0^6 n^{-4}\!
 \sum_{(x,y,z)} B_3(x,y,z)^2 u_xu_yu_z\,
             X_{j-2}(H\cup\{x,y,z\},\varnothing),
\end{equation}
on distinct triples outside $H$. The minus sign comes from three
uses of $-u_y$ in \eqref{eq:fresh}. The coefficient is a square
without conjugation, since both factors come from the row expansion.
For $j=1$ the term is zero. Otherwise replace $B_3^2$ by $w^2$
at cost $O(1/n)$, using $B_3=w+O(1)$ and $\sum w=n^3$.
There are $n(n-1)$ ordered blocks of weight $(n-2)^2$ in $w^2$,
and a fraction $O(1/n)$ meet $H$. Thus after normalization by $n^4$
their mass tends to one.

For $U=u_xu_yu_z$ on a uniform ordered block,
$\E_q U=1+O(1/n)$ by \eqref{eq:ceiling}, and
$\E_q|U|^2\le1+O(1/n)$ by \eqref{eq:defect}. Hence
$\E_q|U-1|^2=O(1/n)$. By induction the last factor in
\eqref{eq:triples} equals $Z_{H\cup\{x,y,z\}}P_{j-2}+o(1)$.
We may replace $U$ by $\ov U$ in the average at cost $o(1)$,
since these factors are bounded. Now
$\ov U Z_{H\cup\{x,y,z\}}=Z_H$ exactly, even if a coordinate
vanishes. This gives the second term in \eqref{eq:scalar}
and completes the induction.
\end{proof}

\begin{proof}[Proof of \cref{prop:expansion}]
From \eqref{eq:scalar}, by differentiation of the generating series,
\[
           \sum_{j\ge0}P_j(1)t^j=\exp(C_d t-3\ind_{d=3}t^2).
\]
Fix a bound on $n\tau$. For each fixed $j$, the ratio
$n^r/(m)_r$ tends to one uniformly for $r\le dj$, the cutoff
eventually includes these degrees and $(k)_j/n^j\to d^{-j}$.
Also $\lambda^{k-j}-\lambda^k=o(1)$. By \cref{lem:fixed} the
$j$th summand in \eqref{eq:orders} therefore differs from
$\lambda^k Z_H P_j(1)d^{-j}$ by $o(1)$. The tails are uniformly
small by \cref{cor:tail} and absolute convergence of the generating
series. Evaluating at $t=1/d$ yields
\[
           \pair{\Pi_v(F^k)}{Q_H}
            =\lambda^k Z_H\exp(\beta-\dlt)+o(1).
\]
This holds uniformly for $\tau\le t_0$. Indeed on $n\tau>K$
the sector and the proposed main term are both $O(e^{-K/(4d)})$
by \cref{cor:tail} and $\lambda^k\le e^{-k\tau}$. Choose $K$
large before using the bounded range. There is no need for the
phases $Z_H$ themselves to converge.

Choose $\alpha$ as in \cref{cor:tail}, then $b$ sufficiently
small and $\eps\le t_0$ as in \cref{lem:cover,lem:sectors}.
Adjoin $c$ to the prescribed family of axes and extend it by
\cref{lem:cover}. Use \eqref{eq:read} and \eqref{eq:sectors}.
The constant axis contributes $O(1)$ by \cref{cor:tail}.
All other axes have mean zero, so the sum of their errors is
$o(n)$. Removing $c$ and returning to $u=\sqrt n\,v$ gives
\eqref{eq:expansion} for sufficiently large $n$.
\end{proof}

%% file: localization.tex
\section{Localization of the coefficient}\label{sec:localization}

We prove \cref{lem:sectors}. The obstacle is that a uniform loss
for $|F|$ on the unit sphere need not compensate for the cost of
integrating absolute values in \eqref{eq:pairing}. The following
specialization of the deformation in \cite{steiner}
moves the conjugate variables toward a point where the test
polynomial can be controlled.

\begin{lemma}\label[lemma]{lem:transport}
Let $0<\delta<1$, $n/2\le m=dk\le n$, and let $P$ be homogeneous
of degree $m$. Suppose that for each $w_0\in\C^X$ there exists
$a_0\in[0,1]$ such that
\begin{equation}\label{eq:cut}
 |P(w_0)|\le B(a_0\norm{w_0})^m,\qquad
 a_0^d|F(w_0)|\le((1-\delta)\norm{w_0})^d ,
\end{equation}
where $B\ge0$. For $n$ sufficiently large in terms of $\delta,d$,
\[
                     |\pair{F^k}{P}|\le B(1-\delta/4)^m.
\]
\end{lemma}

\begin{proof}
\emph{Matrix estimates.}
Insert $y$ in the first position of $T$, and arrange the remaining
tensor as an $n$ by $N_0=n^{d-2}$ matrix $M(y)$, with the second
position indexing the rows. For $B_i=M(e_i)$, the vectors $e_i$
being the coordinate vectors, three flattenings give
\[
 \norm{M(y)}_{\HS}\le\norm y,\qquad
 \sum_i B_i^*B_i\le I_{N_0},\qquad \sum_i B_iB_i^*\le I_n.
\]
Indeed, for the last two estimates flatten with the last $d-2$
positions and with the second position, respectively, on one side.
By changing one argument at a time and using symmetry we get
\begin{equation}\label{eq:slice}
 |F(y)-F(y')|\le d\,\norm{M(y-y')}_{\op}
               \max(\norm y,\norm{y'})^{d-1}.
\end{equation}

\emph{Choice of the new variables.}
Take small positive $s,a$ specified below. Define
\[
 f(y)=\tfrac14\tr((M(y)^*M(y))^2),\qquad
 x=\argmin_y\left(\tfrac12\norm{z-y}^2+a f(y)\right),
 \quad p=z-x,\quad w_0=p+s^2 z .
\]
For $A=M(y)$ and $B'=M(y')$ the second real derivative of $f$
in direction $y'$ equals
\[
 \tfrac12\norm{A^*B'+(B')^*A}_{\HS}^2+\norm{B'A^*}_{\HS}^2
       \le 2\norm{A^*B'}_{\HS}^2+\norm{B'A^*}_{\HS}^2 .
\]
It is nonnegative. By the matrix estimates each of
$\sum_i\norm{A^*B_i}_{\HS}^2$ and $\sum_i\norm{B_i A^*}_{\HS}^2$
is at most $\norm A_{\HS}^2$, by cyclically permuting the trace.
Summing over the real basis $e_i,\ii e_i$ gives
$\tr_{\R}\nabla^2 f(y)\le6\norm y^2$.

Coercivity and strict convexity give a unique minimum.
The equation $x+a\nabla f(x)=z$ makes $x$ smooth, with
$0\le Dp=I-(I+H_0)^{-1}\le I$ and $Dp\le H_0$ for
$H_0=a\nabla^2 f(x)$. By homogeneity $\Re\ip x p=4af(x)\ge0$.
Consequently
\begin{equation}\label{eq:prox}
 \norm x,\norm p\le\norm z,\qquad
 a\norm{M(x)}_{\op}^4\le4af(x)\le\norm z^2,\qquad
 \Re\ip{w_0}z\ge\norm p^2+s^2\norm z^2 .
\end{equation}

\emph{The integral identity.}
In \eqref{eq:pairing} replace $\ov z$ in the conjugate polynomial
and the exponent by $\ov{w_0}$ and insert the Jacobian
$\det(\partial_{\ov z}\ov{w_0})$. To justify this operation, put
$W=(1-t)\ov z+t\ov{w_0}$, $A=\partial_{\ov z}W$, and let $J_j$
be the determinant of $A$ with column $j$ replaced by $\partial_t W$.
For any entire function $U(z,W)$ we have
\[
 \partial_t\big(U(z,W)\det A\big)
       =\sum_j\partial_{\ov z_j}\big(U(z,W)J_j\big).
\]
The derivatives on $U$ agree because $AJ=(\det A)\partial_tW$.
When the determinants are differentiated, terms involving two
different columns cancel in pairs by equality of mixed partials.
Use $U=F(z)^k\ov{P(\ov W)}\exp(-\sum_j z_jW_j)$.
For $s<1$ the modulus of the exponential is at most
$e^{-s^2\norm z^2}$ throughout $0\le t\le1$ by \eqref{eq:prox}.
All remaining factors and the needed derivatives grow at most
polynomially for fixed $n$, since $(I+H_0)^{-1}$ is bounded and
the third derivatives of $f$ are linear in $x$. Integration by
parts in real coordinates and integration in $t$ prove the identity.

With $J_0$ multiplication by $\ii$, the complex linear part
$C=(Dp+J_0^{-1}DpJ_0)/2$ is Hermitian positive semidefinite,
with $\tr_\C C=\tr_\R(Dp)/2\le\tr_\R H_0/2$.
Thus $\partial_{\ov z}\ov{w_0}=s^2I_n+\ov C$. Factoring out
$s^2$ and applying $1+t\le e^t$ on eigenvalues yields
\begin{equation}\label{eq:det}
 |\det(\partial_{\ov z}\ov{w_0})|
                 \le (s^2)^n \exp(6a\norm z^2/s^2).
\end{equation}

\emph{The cost of the deformation.}
Let $\rho=\delta/100$, choose $\eta\in(0,1)$ with
$27e\eta/\rho\le\delta/2$, and put
\[
  s=\eta^d/(2d),\qquad a=\rho s^6/6,\qquad
  R_*=\sqrt m+\norm p+s\norm z.
\]
We have $\norm{w_0}\le R_*$ and $\norm{p-w_0}\le s R_*$.
By \eqref{eq:prox}, $\norm{M(x)}_{\op}\le s^{d+1}R_*$
once $as^{4(d+1)+2}m\ge1$. Apply \eqref{eq:slice} from $z$ to
$p$ with radius $R_*/s$, then from $p$ to $w_0$ with radius
$R_*$. This gives
\[
 |F(z)-F(w_0)|\le 2ds R_*^d=(\eta R_*)^d .
\]
Use \eqref{eq:cut} at $w_0$ and the binomial theorem. Since
$\norm{w_0}^2-\norm p^2\le2sR_*^2$, we get
\begin{align*}
 |F(z)^k P(w_0)|
 &\le B\big[((1-\delta)\norm{w_0}+\eta R_*)\norm{w_0}\big]^m\\
 &\le B\big[(1-\delta)\norm p^2+3\eta R_*^2\big]^m .
\end{align*}
Equations~\eqref{eq:prox} and~\eqref{eq:det} bound the Jacobian
times the exponential by
\[
       (s^2)^n e^{-\norm p^2-\rho s^2\norm z^2}
                   e^{-(1-3\rho)s^2\norm z^2}.
\]
For $u=\norm p/\sqrt m$, $v=s\norm z/\sqrt m$,
\[
 u^2 e^{1-u^2-\rho v^2}\le1,\qquad
 (1+u+v)^2e^{1-u^2-\rho v^2}\le9e/\rho .
\]
Thus the polynomial bound times the first exponential is at most
$B(m/e)^m(1-\delta/2)^m$. Use $(m/e)^m\le m!$. The remaining
Gaussian with prefactor $(s^2/\pi)^n$ integrates to $(1-3\rho)^{-n}$.
Since $n\le2m$ and $(1-\delta/2)(1-3\rho)^{-2}\le1-\delta/4$,
the claim follows.
\end{proof}

\begin{proof}[Proof of \cref{lem:sectors}]
From $t\le e^{t-1}$ for $t\ge0$,
\[
              |Q_H(z)|\le e^4\exp(n(\norm z^2-1)/2).
\]
On the unit sphere, write $z=y+x$ as in \cref{sec:directions}.
Cauchy's bound for the coefficients of $Q_H(y+tx)$ on $|t|=1$
gives $|\Pi_v Q_H|\le(n+1)e^4$. If $\norm x^2\le\alpha/8$,
use $|t|=e$ instead. The extra cost is at most
$\exp(4n\norm x^2)$ and the discarded degrees cost at most
$e^{-\alpha n}$. Thus $|Q_H-\Pi_vQ_H|\le(n+1)e^4e^{-\alpha n/2}$.
If $\norm y^2\le\alpha/8$, dilate $y$ instead. The degrees kept
in $y$ are at least $m-l\ge\alpha n$, yielding the same bound
for $|\Pi_vQ_H|$.

Put $P=Q_H-\sum_{v\in\cV}\Pi_v Q_H$. On the unit sphere
$|P|\le B=(1+2n(n+1))e^4$. If $1-|\ip v z|\le4b$ for a selected
$v$, then $\norm x^2\le8b$ and for every other selected $v'$,
$|\ip{v'}z|^2\le2(b^2+8b)\le\alpha/8$. Thus
$|P|\le B e^{-\alpha n/2}$ there. Outside these caps,
$|F|\le1-\eps$ by \cref{lem:cover}.
Take $0<\delta\le\min(\eps/d,\alpha/4)$. Inside the caps choose
$a_0=1-\delta$ in \eqref{eq:cut}, using
$(1-\delta)^m\ge e^{-2\delta n}$. Elsewhere take $a_0=1$.
Homogeneity extends the bounds to all vectors.
By \cref{lem:transport} the residual is exponentially small.
Transfer each projection to the first argument of the pairing
to obtain \eqref{eq:sectors}.
\end{proof}

%% file: disclosure.tex
\section*{Use of artificial intelligence}
The author directed the project and selected the question and results.
Astra 6.3, used through Codex, developed the original arguments.
Astra 6.3 also developed the common proof for the three families, wrote the
Lean formalization and the manuscript, and checked references.
Separate sessions of the same model were used for mathematical review and
for the audit of the formal statements. Claude Opus 5.6 (Anthropic) was
used for a further literature search, a last check of the formal statements
and small edits of the text. No human expert has reviewed the proofs.